\documentclass[12pt,a4paper]{article}
\usepackage[margin=25mm,top=24mm,bottom=24mm,headheight=14pt,headsep=9mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,xcolor}
\usepackage{hyperref}
\definecolor{ink}{HTML}{182E46}
\definecolor{accent}{HTML}{006C70}
\hypersetup{colorlinks=true,urlcolor=accent,linkcolor=accent,citecolor=accent,
 pdftitle={The square-root exponent in metric cotype}}
\newcommand{\E}{\mathbb E}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}

\newcommand{\en}{\mathcal E}
\newcommand{\lo}{\mathcal L}
\newcommand{\sg}{\operatorname{sgn}}

\newcommand{\qn}[1]{\left\lVert #1\right\rVert_q}

\newcommand{\hd}[2]{\noindent{\sffamily\bfseries\color{accent}\small #1}\par
  \vspace{2pt}{\LARGE\bfseries\color{ink}#2\par}\vspace{5pt}}
\newcommand{\lead}[1]{\par\medskip\noindent{\bfseries\color{ink}#1}\enspace}
\newcommand{\inlinehead}[1]{\textbf{\color{accent}#1}}
\makeatletter
\def\ps@note{\def\@oddhead{\color{accent}\sffamily\footnotesize METRIC COTYPE\hfill
  \color{ink}PREPRINT\quad / \quad 14 DECEMBER 2026}%
\def\@oddfoot{\sffamily\small\color{ink}\hfill\thepage}%
\let\@evenhead\@oddhead\let\@evenfoot\@oddfoot}
\makeatother
\newcommand{\contributors}{}
\begin{document}
\hd{01 \quad METRIC GEOMETRY}{The square-root exponent in metric cotype}

\ifx\contributors\empty\else\contributors\par\medskip\fi
\inlinehead{Abstract.}
For $2\le q<\infty$, the infimum of the universal scaling exponents
in metric cotype $q$ is $1/2$. We prove the upper bound
$O(n^{1/2+\delta})$ for every $\delta>0$ by block induction and
Gaussian reflection. For $q>2$, we adapt the snowflake
construction of Cheng and Liu to give a direct proof of the lower bound
$m\gtrsim\sqrt n$ in a single space of cotype $q$.
The upper bound has been formalised in Lean.

\lead{The inequality.}
A real Banach space $X$ has cotype $q$ with constant $C\ge0$ if every finite
family in $X$ satisfies
\begin{equation}\label{cot}
  \Big(\sum_i\|v_i\|^q\Big)^{1/q}
  \le C\Big(\E_\sigma\Big\|\sum_i\sigma_i v_i\Big\|^q\Big)^{1/q}.
\end{equation}
Let $2\le q<\infty$ and let $\sigma_i$ be independent uniform signs.
For even $m\ge2$ and $n\ge1$, take $(x,\varepsilon)$ uniform on
$\Z_m^n\times\{-1,1\}^n$, where $\Z_m=\Z/m\Z$. Set
\[
 \en(f)=\|f(x+\varepsilon)-f(x)\|_{L_q(x,\varepsilon)},\qquad
 \lo(f)=\Big(\sum_{j=1}^n\E_x
 \|f(x+\tfrac m2e_j)-f(x)\|^q\Big)^{1/q}.
\]
We call a scale $m$ admissible with constant $\Gamma>0$ if every
$f:\Z_m^n\to X$ satisfies
\begin{equation}\label{goal}
 \boxed{\qquad \lo(f)\le \Gamma m\,\en(f).\qquad}
\end{equation}
We require $\Gamma$ to be independent of the dimension.

\lead{Theorem 1.}
For every $\delta>0$ there is $A>0$ such that for each $q\ge2$ and $C\ge0$
there is a $\Gamma>0$ for which \eqref{goal} holds in every space
satisfying \eqref{cot} whenever
\[
 \boxed{\displaystyle 4\mid m,\qquad m\ge A n^{1/2+\delta}.}
\]
Taking $m=4\lceil A n^{1/2+\delta}/4\rceil$ gives an admissible side
$m\le (A+4)n^{1/2+\delta}$.

\lead{Theorem 2.}
For each $q>2$ there is a single separable space $X_q$ of cotype $q$
with constant at most $\pi$ in which every admissible $m$ satisfies
\[
 \boxed{\displaystyle m\ge 2^{1-q/2}\Gamma^{-q/2}\sqrt n.}
\]
For $q=2$ the same bound already holds for $X=\R$.

\lead{Conventions and previous bounds.}
Mendel and Naor \cite{MN} average over $\{-1,0,1\}^n$ and obtain
the scale $n^{1/q}$ for $K$-convex spaces of cotype $q$.
Eskenazis, Mendel and Naor \cite[Section~4]{EMN} compare this
formulation quantitatively with the sign formulation \eqref{goal}.
We use the latter throughout, as in Mendel \cite{M}, who obtained
$O(n^{1/2+1/q})$ in general. The endpoint $O(\sqrt n)$ remains open.

\newpage
\hd{02 \quad UPPER BOUND}{Restriction to a block}

We write $a\lesssim_{p,q} b$ for $a\le c(p,q)b$. Choose an integer $p>1/\delta$. For an even integer $t\ge2$ set
\[
 H=t^p,\qquad k=H^2,\qquad s=tH,\qquad
 n_j=k^j,\qquad m_j=4H s^j\quad(0\le j\le p).
\]
Here $H$ is the largest smoothing width and $s$ is the stride.
Both $k$ and $s$ remain fixed throughout the induction.
Each step replaces dimension $d=n_j$ and side $m=m_j$ by dimension
$N=kd$ and side $M=ms$. Here $N=H^{2j+2}\le m^2$ because $s\ge H$.

\lead{Block estimates.}
Write $E=\en(f)$ for $f:\Z_M^N\to X$ and $\Delta_v=\tau_v-I$, where
$\tau_v f(x)=f(x+v)$. Split the coordinates into $k$ blocks $I_i$ of size $d$.
Let $v_i$ have independent signs on block $i$ and zeros elsewhere.
We seek maps $g_i:\Z_M^N\to X$ with
\begin{equation}\label{round}
 \max_i\qn{g_i-f}\lesssim_{p,q}sE,\qquad
 \Big(\sum_i\qn{\Delta_{s v_i}g_i}^q\Big)^{1/q}
 \lesssim_{p,q,C} sE .
\end{equation}
Norms here include the uniform base point $x$ and all displayed block
directions. The directions are mutually independent.

\lead{Inductive reduction.}
Suppose \eqref{goal} holds in dimension $d$ at side $m$ with constant
$\Gamma_j$. Apply it to $z\mapsto g_i(x+s z)$, inserting $z\in\Z_m^d$
in block $i$ only. Average over $x$. The short step becomes $s v_i$,
and the half-turn becomes exactly $M/2$. Thus
\[
 \sum_{a\in I_i}\qn{\Delta_{(M/2)e_a}g_i}^q
 \le (\Gamma_j m)^q\qn{\Delta_{s v_i}g_i}^q .
\]
Replacing $g_i$ by $f$ costs at most $2\qn{g_i-f}$ per coordinate.
Minkowski and \eqref{round} give
\[
 \lo(f)\lesssim_{p,q,C} (N^{1/q}+\Gamma_j m)sE
 \le (1+\Gamma_j)ME .
\]
In dimension one, telescope along $m_0/2$ unit steps. Thus $p$ steps
give a constant depending only on $p,q,C$.

\lead{Choice of scale.}
Take $t=2\lceil n^{1/(2p^2)}\rceil$. Then $n_p=t^{2p^2}\ge n$,
so the extra coordinates may be ignored. The final side satisfies
\[
 m_p=4t^{p^2+2p}\le 4^{1+p^2+2p} n^{1/2+1/p}.
\]
The initial side $4H$ contributes $1/(2p)$ to the exponent, and the
$p$ extra factors of $t$ together contribute another $1/(2p)$. Since $1/p<\delta$, this
gives the required order of growth.

\newpage
\linespread{1.15}\selectfont
\setlength\parskip{6pt}
\hd{03 \quad UPPER BOUND}{Translations on the product space}

Let $\varepsilon$ be a full sign vector on the $N$ coordinates, with
$v_i$ its restriction to $I_i$, extended by zero. Work in
\[
 Y=L_q\big((x,\varepsilon);X\big),\qquad y_0(x,\varepsilon)=f(x).
\]
The norm on $Y$ is denoted by $\|\cdot\|$. Applying \eqref{cot} pointwise
and summing the $q$-th powers shows that $Y$ has cotype $q$ with the
same constant $C$. For $a\in\Z^k$ define commuting linear isometries
\[
 (T_a y)(x,\varepsilon)=y\Big(x+2\sum_{i=1}^k a_i v_i,\varepsilon\Big).
\]
Translations preserve the uniform law of $x$ for each fixed sign pattern.

\lead{Even displacements.}
For integers $b_j$ with $|b_j|\le r$,
\begin{equation}\label{even}
 \|\Delta_{(2b_j\varepsilon_j)_j} f\|\le 2r E .
\end{equation}
Absorb negative signs into $\varepsilon$. In step $l=1,\ldots,\lfloor r\rfloor$,
move by $2\varepsilon_j$ on the subset $|b_j|\ge l$. The step equals
$\varepsilon-\varepsilon'$ where $\varepsilon'$ flips this fixed subset.
Both sign vectors are uniform. The triangle inequality and translation
invariance in $x$ bound its cost by $2E$. The steps may reuse the same
signs. Thus, with $K=2E$,
\begin{equation}\label{liporbit}
 \|T_a y_0-T_b y_0\|\le K\|a-b\|_\infty .
\end{equation}

\lead{Translations omitting a block.}
For each $i$, let $\mathcal H_i$ be the closed convex hull of
$T_a y_0$ with $a_i=0$. Every $y\in\mathcal H_i$ is independent of
the signs in $I_i$ in the pointwise sense that changing only those signs
leaves its value unchanged. If a bounded linear operator $L$ commutes
with every $T_a$, then
\begin{equation}\label{transfer}
 \|Ly\|\le\|Ly_0\|\qquad(y\in\mathcal H_i).
\end{equation}
Indeed, the norms agree at every generating translate. We will smooth
inside $\mathcal H_i$ and use \eqref{transfer} to compare all the resulting
maps with a single Gaussian average of $y_0$.

\lead{Reduction to an estimate in $Y$.}
We need $y_i\in\mathcal H_i$ close to $y_0$ such that
\[
 \Big(\sum_i\|(T_{(s/2)e_i}-I)y_i\|^q\Big)^{1/q}\lesssim_{p,q,C}sE.
\]
Averaging $y_i$ over the signs will give $g_i$. The omission of block $i$ will justify this last step.

\newpage
\hd{04 \quad UPPER BOUND}{Gaussian reflection at a fixed width}

Let $Z$ be a standard Gaussian vector in $\R^k$. For $h\ge1$ define
$b_h(z)_j=\lfloor h z_j\rfloor$ and set
\[
 P_h y=\E_Z T_{b_h(Z)}y,\quad
 F(z)=T_{b_h(z)}y_0,\quad
 V_i(h)=\E_Z\, (Z_i/h)F(Z).
\]
The averages are well defined since there are only finitely many distinct
translations. Fix any set $S$ of exactly $h^2$ blocks. For each choice of
signs $\sigma_i$ we claim
\begin{equation}\label{signed}
 \boxed{\displaystyle \Big\|\sum_{i\in S}\sigma_i V_i(h)\Big\|\le 2K .}
\end{equation}

\lead{Reflection estimate.}
Take $u_i=\sigma_i/h$ on $S$ and zero elsewhere. Then $\|u\|_2=1$,
$W=\langle u,Z\rangle$ is standard normal, and the signed sum is
$\E_Z W F(Z)$. Reflection $Z'=Z-2Wu$ preserves the Gaussian law and
reverses $W$. Each entry of $hZ$ moves by at most $2|W|$.
Rounding increases this bound by at most one. By \eqref{liporbit},
\[
 2\|\E_Z W F(Z)\|
 =\|\E_Z W(F(Z)-F(Z'))\|
 \le K\E_Z\big(|W|+2W^2\big)\le 3K .
\]
This implies \eqref{signed}. The argument uses no independence among the rounded shifts after reflection.

\lead{Application of cotype.}
For $h=t^\ell$, $1\le\ell\le p$, partition the $k$ blocks into
$(H/h)^2$ groups of size $h^2$. Apply \eqref{cot} in $Y$ to each group
and add. This is the only step using the geometry of $X$.
\begin{equation}\label{agg}
 \sum_i \big(h\|V_i(h)\|\big)^q
 \le (H/h)^2(2ChK)^q\le(2CHK)^q.
\end{equation}
The last inequality uses $q\ge2$ and $h\le H$. At $q=2$ the group
count exactly compensates for the square of the width. For example, when
$H=4$, the widths $2$ and $4$ use four groups of four blocks and one
group of sixteen, respectively.

\lead{Choice of the group size.}
With $b$ active blocks, a unit normal has entries $\sigma_i/\sqrt b$.
The reflection moves each unrounded coordinate by at most
$2h|W|/\sqrt b$. The factor in front of the Gaussian integral is
$\sqrt b/h$. Taking $b=h^2$ keeps the contribution from rounding
bounded while testing as many blocks as this estimate permits.

\newpage
\hd{05 \quad UPPER BOUND}{A rounded Gaussian difference}

Write $D_i=T_{e_i}-I$ and $\mu=\E|Z_i|\le1$. We need to estimate
$D_i P_h y_0$ using $V_i(h)$. Since the rounded path is discontinuous, we differentiate
the translated Gaussian density.

\lead{An integral over one cell.}
For a bounded measurable function $G$ taking values in a
finite-dimensional subspace of $Y$, let $U$ be standard normal with
density $\varphi$. For $a>0$,
\begin{align}
 \int_0^a\E[U G(U+r)]\,dr
 &=\int_{\R} G(v)\int_0^a (v-r)\varphi(v-r)\,dr\,dv \notag\\
 &=\int_{\R} G(v)\big[\varphi(v-a)-\varphi(v)\big]\,dv \notag\\
 &=\E[G(U+a)-G(U)]. \label{cell}
\end{align}
The first line uses translation and Fubini, justified by
$a\,\mu\sup_v\|G(v)\|<\infty$. The second uses the derivative of
$\varphi(v-r)$ with respect to $r$.

\lead{Application to a single coordinate.}
Fix the entries of $Z$ outside $i$ and put $G(v)=F(Z_1,\ldots,
Z_{i-1},v,Z_{i+1},\ldots,Z_k)$. Its range is finite. Take $a=1/h$.
Then $G(v+a)=T_{e_i}G(v)$, and for $0\le r\le a$ the two rounded
vectors for $G(v+r)$ and $G(v)$ differ in at most one entry by
at most one. Hence $\|G(v+r)-G(v)\|\le K$ by \eqref{liporbit}.

Subtract $a\E[U G(U)]$ from \eqref{cell} and average in the fixed
entries. The integral of the difference has norm at most $a\mu K$, since
\[
 \left\|\int_0^a\E\big[U(G(U+r)-G(U))\big]\,dr\right\|
 \le \int_0^a \E|U|\,K\,dr=a\mu K.
\]
In particular,
\begin{equation}\label{unit}
 h\|D_i P_h y_0\|\le h\|V_i(h)\|+2\mu K.
\end{equation}
We have allowed a factor two in the error, as in the formal proof.

\lead{Summation of the errors.}
The $q$-norm of the constant family $(K)_{i=1}^k$ is
$k^{1/q}K=H^{2/q}K\le HK$. Thus both terms in \eqref{unit}
fit the bound in \eqref{agg} up to a constant. By \eqref{transfer},
the left side remains bounded by the same right side for any
$y\in\mathcal H_i$ in place of $y_0$.

\newpage
\hd{06 \quad UPPER BOUND}{The inductive estimate on a single block}

Write $P_h^{(-i)}$ for the same average as $P_h$ with entry $i$ of
$b_h(Z)$ set to zero. Starting with $y_{0,i}=y_0$, set
\[
 y_{\ell,i}=P_{t^\ell}^{(-i)}y_{\ell-1,i},\qquad 1\le\ell\le p.
\]
Each average is a convex combination of translations that fix the omitted entry, so $y_{\ell,i}\in\mathcal H_i$. We shall find numbers
$B_{\ell,i}\ge0$ such that for $h=t^\ell$ and every integer $a$,
\begin{equation}\label{mod}
 h\|(T_{a e_i}-I)y_{\ell,i}\|
 \le (|a|+ht) B_{\ell,i}.
\end{equation}
At level zero take $B_{0,i}=K$ by \eqref{liporbit}.

\lead{The induction step.}
Write $w=t^{\ell-1}$, $h=tw$, $y=y_{\ell-1,i}$,
$u=P_h y$ and $v=P_h^{(-i)}y$. Couple the two averages using the
same $Z$. By translation invariance and \eqref{mod} at width $w$,
\[
 \|v-u\|\le \E\|(T_{\lfloor h Z_i\rfloor e_i}-I)y\|
 \le \frac{h\mu+1+wt}{w} B_{\ell-1,i}
 \le t(\mu+2) B_{\ell-1,i}.
\]
On the other hand, telescoping $|a|$ unit steps, reversing the path
for $a<0$, and using \eqref{unit} gives
\[
 h\|(T_{a e_i}-I)u\|\le |a|\big(h\|V_i(h)\|+2\mu K\big).
\]
Replacing $u$ by $v$ adds at most $2h\|v-u\|$. Thus \eqref{mod}
holds with
\[
 B_{\ell,i}= h\|V_i(h)\|+2\mu K+2(\mu+2)B_{\ell-1,i}.
\]
Minkowski, \eqref{agg} and $k^{1/q}\le H$ yield
\[
 \|B_\ell\|_{\ell_q}\le(2C+2\mu)HK+2(\mu+2)\|B_{\ell-1}\|_{\ell_q}.
\]
The number of levels $p$ is fixed. Therefore $\|B_p\|_{\ell_q}
\lesssim_{p,C}HK$. Putting $a=s/2$ and $h=H$ into \eqref{mod}
gives
\[
 \Big(\sum_i\|(T_{(s/2)e_i}-I)y_{p,i}\|^q\Big)^{1/q}
 \le \tfrac32 t\|B_p\|_{\ell_q}\lesssim_{p,C} sK.
\]

\newpage
\hd{07 \quad UPPER BOUND}{Return to the torus}

\lead{Approximation error.}
Since $k=t^{2p}$, setting $c_p=\E |Z_1|^{2p}$ gives
\[
 \E\max_i |Z_i|\le \E\Big(t+
     t^{1-2p}\sum_i|Z_i|^{2p}\Big)=t(1+c_p).
\]
Indeed, the first term covers maxima at most $t$ and the sum covers
larger ones. By \eqref{transfer} and \eqref{liporbit}, the change
at width $h$ satisfies
\[
 \|y_{\ell,i}-y_{\ell-1,i}\|\le\|(P_h^{(-i)}-I)y_0\|
 \le K(1+h\,\E\max_j|Z_j|)\le Ks(2+c_p).
\]
Consequently $\|y_{p,i}-y_0\|\le pKs(2+c_p)$.

\lead{Averaging over the signs.}
Set $g_i(x)=\E_\varepsilon y_{p,i}(x,\varepsilon)$. Jensen gives
$\qn{g_i-f}\le\|y_{p,i}-y_0\|$. For the stride choose a fresh sign
vector in block $i$. Jensen in the original signs gives the bound by
the cost on $y_{p,i}$ with this fresh direction. As $y_{p,i}$ ignores
the original signs in block $i$, we can exchange them with the fresh
ones without changing the average. Writing $\eta$ for the fresh direction, we obtain
\[
 \qn{\Delta_{s v_i}g_i}
 \le \big\|\Delta_{s\eta}y_{p,i}\big\|_{L_q(x,\varepsilon,\eta)}
 =\|(T_{(s/2)e_i}-I)y_{p,i}\|.
\]
The integer $s/2$ exists because $t$ is even. Now \eqref{mod} and
the bound on $B_p$ prove \eqref{round}. Page 2 supplies an admissible
side $m_p\le A n^{1/2+\delta}$.

\lead{Passage to larger sides.}
Let $m$ be admissible and $M\ge m$, both multiples of four.
Put $\lambda=M/m$ and $b(z)=2\lfloor\lambda z/2\rfloor\bmod M$.
The lift gains $M$ over a period and exactly $M/2$ over a half-period.
Apply \eqref{goal} to $z\mapsto f(x+b(z))$ coordinatewise, averaging
$q$-th powers in a uniform $x\in\Z_M^n$. Long chords are exact.
The short displacement $b(z+\varepsilon)-b(z)$ has independent even
entries of magnitude at most $\lambda+2$ using the lift. Each is
symmetric by $(z_j,\varepsilon_j)\mapsto(z_j+\varepsilon_j,-\varepsilon_j)$.
The translated base point is independent of the displacement. Conditional
on magnitudes, \eqref{even} gives
\[
 \lo(f)\le\Gamma m(\lambda+2)\en(f)\le3\Gamma M\en(f).
\]
Taking $m=m_p$ proves Theorem 1.\hfill$\square$

\newpage
\linespread{1}\selectfont
\setlength\parskip{4pt}
\hd{08 \quad LOWER BOUND}{The random hyperplane test}

Fix $q>2$ and put $\alpha=1-2/q$. We follow Cheng and Liu
\cite[Section~2]{CL} in defining the truncated metrics $d_R$ and their
associated Lipschitz-free norms $P_R$. We give a direct proof for the
finite metric spaces needed here.

\lead{The norms at a fixed radius.}
On a finite metric space $(S,d)$ let $V$ be the real signed measures
of total mass zero. At radius $R>0$ put
\[
 d_R(x,y)=\min\{1,d(x,y)/R\},\qquad
 P_R(\mu)=\max_{|g(x)-g(y)|\le d_R(x,y)}\sum_{x\in S}\mu(x)g(x).
\]
The constraint holds for all pairs. Constants do not affect the pairing,
so we may centre the range of $g$ in $[-1/2,1/2]$. This gives compactness.
The test functions separate signed measures, since one can scale any
function on a finite metric space to meet the constraint. Thus $P_R$
is a norm.

\lead{The key estimate.}
For $t_j>0$ with $\sum_j t_j^2=1$ we claim
\begin{equation}\label{oneR}
 \boxed{\displaystyle
 \sum_j t_j P_{R/t_j}(\mu_j)
 \le \pi\,\E_\sigma P_R\Big(\sum_j\sigma_j\mu_j\Big).}
\end{equation}
Choose centred maximisers $g_j$ on the left. Put
\[
 a_j(x)=\sin(t_jg_j(x)),\qquad b(x)=\sqrt{1-\|a(x)\|_2^2}.
\]
Then $\|a(x)\|_2\le1/2$ and $b(x)\ge\sqrt3/2$. The reason for using
a different radius for each test is the cancellation of the dimension in
\begin{equation}\label{lip}
 \|a(x)-a(y)\|_1\le\sum_jt_j|g_j(x)-g_j(y)|
 \le\sum_jt_j^2\,d(x,y)/R=d(x,y)/R .
\end{equation}

Let $\gamma_0,\gamma_1,\ldots,\gamma_k$ be independent standard Gaussians,
where $k$ is the number of measures. Write $\sigma_j=\sg\gamma_j$ for
$j\ge1$. Define the scalar function
\[
 F_\sigma(x)=\E\left[\sg\left(b(x)\gamma_0+
          \sum_j a_j(x)\gamma_j\right)\,\middle|\,\sigma\right].
\]
For two unit vectors making angle $\theta$, the signs of their scalar
products with a standard Gaussian disagree with probability $\theta/\pi$.
Indeed, in their plane the Gaussian direction is uniform, and the two
sectors of disagreement have total angle $2\theta$.
Apply this to $(b(x),a(x))$ and the $j$-th coordinate vector to get
\begin{equation}\label{arc}
 \E_\sigma \sigma_j F_\sigma(x)=\tfrac2\pi\arcsin a_j(x)
 =\tfrac2\pi\, t_j g_j(x).
\end{equation}
The extra coordinate $\gamma_0$ keeps the conditional sign average
smooth enough to use as a distance test.

\newpage
\hd{09 \quad LOWER BOUND}{From one radius to all distances}

\lead{Proof of the estimate at a fixed radius.}
Let $\Phi$ and $\varphi$ denote the standard normal distribution function
and density. Averaging first in $\gamma_0$ replaces the sign by
$H(s,b)=2\Phi(s/b)-1$ with $s=\sum_j a_j\gamma_j$. On $b\ge\sqrt3/2$,
both partial derivatives have modulus at most one, since they have
magnitudes $2\varphi(u)/b$ and $2|u|\varphi(u)/b$ at $u=s/b$.
Also $|b(x)-b(y)|\le\|a(x)-a(y)\|_1$ by the difference of squares.
The conditional means of $|\gamma_j|$ remain below one. Hence
\[
 |F_\sigma(x)-F_\sigma(y)|
 \le 2\|a(x)-a(y)\|_1\le 2d(x,y)/R .
\]
As $|F_\sigma|\le1$, the function $F_\sigma/2$ is admissible for $P_R$.
The pairing in \eqref{arc} gives the desired estimate \eqref{oneR}.
\[
 \frac{2}{\pi}\sum_j t_jP_{R/t_j}(\mu_j)
 =\E_\sigma\Big\langle\sum_j\sigma_j\mu_j,F_\sigma\Big\rangle
 \le 2\,\E_\sigma P_R\Big(\sum_j\sigma_j\mu_j\Big).
\]

\lead{Integration over the radii.}
Define
\[
 N(\mu)=\alpha(1-\alpha)\int_0^\infty R^{\alpha-1}P_R(\mu)\,dR .
\]
This is a norm because $P_R$ decreases with $R$ and is bounded by
$\|\mu\|_1\min\{1,\operatorname{diam}(S)/R\}$. The distance function
$d_R(\cdot,y)$ attains $P_R(\delta_x-\delta_y)=d_R(x,y)$.
Writing $r=d(x,y)>0$ and splitting the integral at $r$ gives
\[
 N(\delta_x-\delta_y)=\alpha(1-\alpha)
 \left(\frac{r^\alpha}{\alpha}+\frac{r^\alpha}{1-\alpha}\right)=r^\alpha .
\]

Integrate \eqref{oneR} with the same weight. In term $j$ substitute
$R=t_j u$ to obtain
\[
 \sum_j t_j^{1+\alpha}N(\mu_j)
 \le \pi\,\E_\sigma N\Big(\sum_j\sigma_j\mu_j\Big).
\]
Since $(1+\alpha)q'=2$ for $q'=q/(q-1)$, these coefficients fill
the nonnegative $\ell_{q'}$ unit sphere by continuity. Duality and
Jensen give \eqref{cot} with $C=\pi$.

\lead{Application to discrete tori.}
Use $S=\Z_m^n$ with
$d(x,y)=\max_j\min_{l\in\Z}|x_j-y_j+lm|$. Take $X_q$ to be the
$\ell_q$ sum of the spaces $(V,N)$ over all $n$ and even $m$.
It is separable, and \eqref{cot} sums in the $q$-th power.
In the corresponding summand take $f(x)=\delta_x-\delta_0$. Then
\[
 \en(f)=1,\qquad \lo(f)=n^{1/q}(m/2)^\alpha,\qquad
 \eqref{goal}\ \Longrightarrow\
 m^{2/q}\ge 2^{-\alpha}\Gamma^{-1}n^{1/q}.
\]
Raising to $q/2$ proves the lower bound. For $q=2$ take
$f(x)=\mathbf1_{\{x=0\}}$ on the torus. Every nonzero shift has the
same $L_2$ cost, so $\lo(f)=\sqrt n\,\en(f)$.\hfill$\square$

\newpage
\linespread{1}\selectfont
\hd{10 \quad DISCUSSION}{Relation to earlier work}

The smoothing and approximation scheme of Giladi, Mendel and Naor
\cite{GMN} has a quantitative obstruction at the scale
$n^{1/2+1/q}$. Mendel \cite{M} reaches that scale. The proof above
uses a different induction. It bounds a stride inside each block,
then uses the lower-dimensional metric inequality to obtain the
coordinate chords. In particular, \eqref{agg} tests at most $h^2$
blocks at width $h$. We never require a single kernel to supply the
signed coordinate estimate in the full dimension.

Cheng, Wang and Xiang \cite{CWX} obtain sharp scaling for $L_1$
by nonlinear cut smoothing.

\lead{Comparison of conventions.}
By \cite[Section~4]{EMN}, the sign inequality in dimensions
$1,\ldots,n$ at the same side implies the original inequality in
dimension $n$, up to a universal factor in $\Gamma$. Theorem~1
applies at this common side since $k^{1/2+\delta}\le n^{1/2+\delta}$
for $k\le n$. Conversely, the original inequality implies the sign
inequality at twice the side, again up to a universal factor.

\lead{The lower bound.}
Cheng and Liu \cite[Proposition~2.1]{CL} prove that the Lipschitz-free
space over an $\alpha$-snowflake has cotype $r$ for every
$r>2/(1-\alpha)$.
For fixed $q>2$, their result on finite tori gives lower exponents
approaching $1/2$ as $\alpha\uparrow1-2/q$. For Theorem~2 we use
a simplified direct argument based on their construction.
The test in \eqref{oneR} assigns radius $R/t_j$ to the $j$th measure.
Integrating in $R$ gives the required cotype estimate for the norm $N$
at $\alpha=1-2/q$. For instance, when $q=4$ the short steps have length
one and the long chords have length $\sqrt{m/2}$. Taking
$m\asymp n^{1/4}$ would force $\Gamma\gtrsim n^{1/8}$.

\lead{Formal verification and AI use.}
The Lean formalisation is tagged
\href{https://github.com/BroadbentJim/lean-sharp-metric-cotype/tree/v1.0.0}{\texttt{v1.0.0}}
(\href{https://github.com/BroadbentJim/lean-sharp-metric-cotype/commit/40dc1ac00ce07303ee416324a485cc25b33a2a70}{commit \texttt{40dc1ac}}).
In \href{https://github.com/BroadbentJim/lean-sharp-metric-cotype/blob/40dc1ac00ce07303ee416324a485cc25b33a2a70/Statement.lean}{\texttt{Statement.lean}}, the declarations \texttt{theorem1} and
\texttt{one\_side} in the namespace \texttt{SharpMetricCotype} formalise
Theorem~1 and its rounding corollary in Lean 4.36.0 with Mathlib.
Theorem~2 has a written proof only. OpenAI's Codex was used extensively
in developing the proofs, writing and checking the Lean formalisation,
and drafting the manuscript.

\begingroup\small
\renewcommand{\refname}{References}

\endgroup

\begin{thebibliography}{99}
\setlength{\itemsep}{3pt}
\bibitem{CL} L. Cheng and C. Liu.
\emph{A coarsely and uniformly universal Banach space with finite cotype}.
\href{https://arxiv.org/abs/2612.09743}{arXiv:2612.09743} (2026).
\bibitem{CWX} Q. Cheng, Y. Wang and B. Xiang.
\emph{Sharp metric cotype inequalities for $L_1$ via nonlinear cut smoothing}.
\href{https://arxiv.org/abs/2609.08749}{arXiv:2609.08749} (2026).
\bibitem{EMN} A. Eskenazis, M. Mendel and A. Naor.
\href{https://arxiv.org/abs/1808.02179}{\emph{Nonpositive curvature is not coarsely universal}}.
Invent. Math. \textbf{217} (2019), 833--886.
\bibitem{GMN} O. Giladi, M. Mendel and A. Naor.
\emph{Improved bounds in the metric cotype inequality for Banach spaces}.
J. Funct. Anal. \textbf{260} (2011), 164--194.
\bibitem{M} M. Mendel.
\emph{Improved scaling in the metric cotype inequality}.
\href{https://hexagonmath.org/2611.00209v1}{Hexagon 2611.00209v1}
(2026), Theorem 1.2 and Section 5.
\bibitem{MN} M. Mendel and A. Naor.
\emph{Metric cotype}. Ann. of Math. (2) \textbf{168} (2008), 247--298.
\end{thebibliography}
\end{document}